\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=155mm,height=223mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\definecolor{ink}{RGB}{35,77,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A support function bound for maximal perimeters of inscribed odd stars},
 pdfauthor={a1gaoshanlaiyige}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\N}{\mathbf n}
\newcommand{\T}{\boldsymbol\tau}
\newcommand{\dd}{\mathrm d}
\newcommand{\Lq}{L_q}
\newcommand{\norm}[1]{\lVert #1\rVert}
\begin{document}
\begin{center}
{\LARGE\bfseries A support function bound for maximal\\[4pt]
perimeters of inscribed odd stars\par}
\vspace{10pt}
{\large a1gaoshanlaiyige\par}
\smallskip
28 December 2026
\end{center}

\begin{abstract}
For a planar convex body, consider the longest inscribed star with an odd
number \(q\) of vertices and step \((q-1)/2\) in boundary order.
We compare its length with the maximal star length in a disk having the
same perimeter as the convex body. The excess times the diameter controls the mean square derivative
of the support function after translations are removed. The estimate holds
for bodies with corners. We compute the exact lower bound for the relevant
Fourier multiplier and show that the optimal geometric coefficient is
asymptotic to \(\pi^2/(2q)\).
\end{abstract}

\section{The comparison}
Let \(K\subset\R^2\) be compact and convex with nonempty interior. For odd
\(q=2m+1\ge3\), define
\[
 \Lq(K)=\sup_{x_0,\ldots,x_{q-1}}\sum_{j=0}^{q-1}|x_{j+m}-x_j|,
 \qquad a=\frac{m\pi}{q},\quad s=\sin a,\quad c=\cos a .
\]
The points are distinct and listed counterclockwise on \(\partial K\).
All indices are cyclic. Since \(\gcd(m,q)=1\), the edges form one closed
chain. Its order along the chain differs from boundary order for \(q>3\).
Taking the closure of the ordered configurations leaves the supremum
unchanged.

Write \(\N(\theta)=(\cos\theta,\sin\theta)\), \(\T=\N'\), and
\(h(\theta)=\max_{x\in K}x\cdot\N(\theta)\). Use normalized angular measure
\(\av{g}=(2\pi)^{-1}\int_0^{2\pi}g(\theta)\,\dd\theta\). Set
\[
 \rho=\av h,\qquad u=h-\rho-2\av{h\cos\theta}\cos\theta
                          -2\av{h\sin\theta}\sin\theta,\qquad D=\diam K .
\]
Translation affects only the first harmonics. The function \(h\) is
Lipschitz, so \(u'\) belongs to \(L^2\). Cauchy's perimeter formula gives
\(|\partial K|=2\pi\rho\). On a circle of radius \(\rho\) the forward
angular gaps of the marked edges sum to \(2\pi m\), since each boundary
gap occurs \(m\) times. Concavity of \(\sin(x/2)\) on \([0,2\pi]\) gives
the maximum \(2qs\rho\), attained at equal spacing.

\begin{theorem}\label{thm}
For every such \(K\),
\begin{equation}\label{bound}
 D\big(\Lq(K)-2qs\rho\big)\ \ge\
 A_q\av{|u'|^2},\qquad
 A_q=\frac{q^3\sin^2(\pi/q)}{2(q+1)^2}.
\end{equation}
The perimeter excess vanishes exactly for disks. If \(C_q\) denotes the
largest coefficient valid in \eqref{bound} for all \(K\), then
\begin{equation}\label{best}
 A_q\le C_q\le A_q/s^3,\qquad
 C_q\sim\frac{\pi^2}{2q}\quad(q\to\infty,\ q\ \mathrm{odd}).
\end{equation}
\end{theorem}

\newpage
\section{From transverse displacement to a global bound}
For almost every \(\theta\), the support point in direction \(\N(\theta)\)
is unique and equals
\[
 x(\theta)=h(\theta)\N(\theta)+h'(\theta)\T(\theta).
\]
Indeed, at a differentiability point of \(h\), any support point \(x\)
satisfies \(x\cdot\T(\theta)=h'(\theta)\) since \(h(\cdot)-x\cdot\N(\cdot)\)
has a minimum there. Almost every phase gives differentiability
at all \(q\) equally spaced normals.

The resulting contacts occur in weak boundary order. To see this, approximate
\(K\) by inscribed convex polygons converging in Hausdorff distance. As the
normal turns, the supporting vertices of each polygon advance in boundary
order, with either endpoint allowed at a tie. Their limits at our chosen
normals are the unique contacts of \(K\). Polar angles about a fixed interior
point, interior also to all sufficiently close polygons, preserve this
weak order in the limit. Repeated angles can be separated by arbitrarily
small ordered changes along \(\partial K\), as is seen by perturbing the
nonnegative consecutive angular gaps toward \(2\pi/q\).

For the normals \(\N_j=\N(\alpha+2\pi j/q)\), put
\(e_j=(\N_{j+m}-\N_j)/(2s)\) and denote their contacts by \(x_j\).
Then \(|e_j|=1\) and \(e_{j-m}-e_j=2s\N_j\). Thus
\[
 \sum_j e_j\cdot(x_{j+m}-x_j)=2s\sum_j h(\alpha+2\pi j/q).
\]
For an edge with normal angles \(\phi-a,\phi+a\), its reference direction
is \(\T(\phi)\). The component of its chord \(y\) along \(\N(\phi)\) is
\[
 Th(\phi)=c[h(\phi+a)-h(\phi-a)]-s[h'(\phi+a)+h'(\phi-a)].
\]
Since \(|Th|^2=(|y|-\T\cdot y)(|y|+\T\cdot y)\le 2D(|y|-\T\cdot y)\),
summing and averaging in \(\alpha\) gives
\begin{equation}\label{chord}
 D(\Lq(K)-2qs\rho)\ge(q/2)\av{|Th|^2}.
\end{equation}
This includes zero chords.

\begin{lemma}\label{fourier}
The Fourier multiplier \(\mu_n=2i[c\sin(na)-ns\cos(na)]\) of \(T\)
vanishes at \(0,\pm1\) and satisfies
\[
 \min_{|n|\ge2}\frac{|\mu_n|}{|n|}=2sc\,\frac{q}{q+1},
 \qquad\text{attained precisely at } n=\pm(q+1).
\]
\end{lemma}
\begin{proof}
By symmetry take \(n\ge2\). In the classes \(n\equiv\pm1\bmod q\)
the ratio is \(2sc(1\mp1/n)\). Elsewhere the two grid points closest
to \(\pi/2\) modulo \(\pi\) are excluded, since \(m\) is coprime to \(q\).
Thus \(|\cos(na)|\ge\sin(3\pi/(2q))\ge2c\), using \(c\le1/2\).
The grid also gives \(|\tan(na)|\le s/c\), so the ratio is at least
\(2s|\cos(na)|(1-1/n)\ge2sc\).
\end{proof}
Parseval's identity in \eqref{chord} proves \eqref{bound}, since
\(2sc=\sin(\pi/q)\). Vanishing excess forces \(u=0\), which characterizes
a translated disk.

\newpage
\section{A single harmonic for the upper estimate}
Fix \(q\), put \(n=q+1\), and take the support function
\(h_t=1+t f\), where \(f(\theta)=\cos(n\theta)\).
For \(|t|<1/(n^2-1)\) this defines a strictly convex analytic body \(K_t\).
Indeed \(h_t+h_t''>0\), so the contact curve \(h_t\N+h_t'\T\) has
positive speed in direction \(\T\) and turns once. The mean of \(h_t\) is
one. We prove
\begin{equation}\label{exp}
 \Lq(K_t)=2qs+t^2\frac{qc^2(n-1)^2}{2s}+O_q(|t|^3).
\end{equation}

\paragraph{The order constraint.}
Write \(H_t\) for the homogeneous extension of \(h_t\). For unit vectors
\(e_j\) indexed in \emph{chain order}, define
\[
 F_t(e)=\sum_j H_t(e_{j-1}-e_j).
\]
Choosing \(e_j\) along successive edges of any admissible star gives
\(\Lq(K_t)\le\max_e F_t(e)\) after taking the supremum.
At \(t=0\), if \(\delta_j\in[0,2\pi]\) are the forward angles from
\(e_{j-1}\) to \(e_j\), their sum is \(2\pi p\) for some integer \(p\).
Strict concavity gives \(F_0=\sum_j2\sin(\delta_j/2)\le2q\sin(\pi p/q)
\le2qs\). Equality requires constant increments \(2a\) or \(2\pi-2a\).
The symmetry \(e_j\mapsto-e_{-j-1}\) interchanges these two families and
preserves \(F_t\).

By compactness and uniform convergence of \(F_t\), every maximizer for
small \(|t|\) is close to one of those families. After the symmetry, write
\[
 \theta_j=\alpha+2aj,\qquad e_j=\T(\theta_j+a+v_j),
 \qquad \sum_j v_j=0 .
\]
The directions of \(e_{j-1}-e_j\) have angles
\(\theta_j+(v_{j-1}+v_j)/2\). For small \(v\) their cyclic order agrees
with that of the \(\theta_j\), which advance by \(m\) slots. Their
contacts on \(K_t\) therefore form an admissible star. Its perimeter
dominates the sum of its projections \(F_t(e)\), proving equality at the
maximum for these \(t\).

\paragraph{Optimization at a fixed phase.}
Let \(\mathcal L\) be the cycle Laplacian, \(v^\top\mathcal L v=
\sum_j(v_j-v_{j-1})^2\). With \(f_j=f(\theta_j)\) and \(f'_j=f'(\theta_j)\),
set \(B_j=c(f_j-f_{j+1})+s(f'_j+f'_{j+1})\).
Expanding the exact summands
\[
 2\sin\big(a+(v_j-v_{j-1})/2\big)
 \big[1+t f\big(\theta_j+(v_{j-1}+v_j)/2\big)\big]
\]
and using \(\sum_j f_j=0\) gives, uniformly in \(\alpha\),
\[
 F_t=2qs-\tfrac s4 v^\top\mathcal L v+tB^\top v+
 O_q(\norm v^3+|t|\norm v^2).
\]
On the zero-sum subspace \(\mathcal L\) is positive definite and \(B\)
has zero sum. Comparison with \(v=0\) forces \(\norm v=O_q(|t|)\)
at any maximizer, by absorbing the remainder into the quadratic loss.
Completing the square gives the upper estimate below. Substituting
\(v=(2t/s)\mathcal L^{-1}B\), which is admissible at every phase, gives
the matching lower estimate. Thus
\[
 \Lq(K_t)-2qs=\frac{t^2}{s}\max_\alpha B^\top\mathcal L^{-1}B+O_q(|t|^3).
\]

\newpage
Since \(na=a+m\pi\), the addition formulas yield
\[
 B_j=-2sc(n-1)\sin(n\theta_j+a).
\]
This sampled sine is an eigenvector of \(\mathcal L\) with eigenvalue
\(4\sin^2(na)=4s^2\). Its squared norm is \(q/2\), since \(q\nmid2n\).
Consequently the gain is independent of phase and
\[
 \frac{1}{s} B^\top\mathcal L^{-1}B
 =\frac{q c^2(n-1)^2}{2s},
\]
which proves \eqref{exp}. Here \(\av{|u_t'|^2}=t^2 n^2/2\) and
\(\diam K_t\to2\). Inserting \(K_t\) into \eqref{bound} with its best
coefficient gives
\[
 C_q\le \lim_{t\to0}
 \frac{\diam K_t\,(\Lq(K_t)-2qs)}{\av{|u_t'|^2}}
 =\frac{2qc^2}{s}\Big(\frac q{q+1}\Big)^2=\frac{A_q}{s^3}.
\]
As \(q\) increases through odd integers, \(s=\cos(\pi/(2q))\to1\)
and \(A_q\sim\pi^2/(2q)\). This proves \eqref{best}. The perturbation
limit was taken separately for each \(q\).

\section{Scope and related results}
For triangles, \eqref{bound} gives \(A_3=81/128\). The Fourier estimate
is sharp even on support functions, as \(h_t\) shows. The exact value
of the geometric coefficient \(C_q\) at a fixed order remains undetermined
by these bounds. The relative width of the interval in \eqref{best}
is \(s^{-3}-1=3\pi^2/(8q^2)+O(q^{-4})\).

For smooth, positively curved Birkhoff tables, Baranzini, Bialy and
Sorrentino \cite[Theorem~4.1]{bbs} proved the equal-perimeter disk
comparison for Mather's \(\beta\)-function and disk rigidity at rational
rotation numbers in \((0,1/2)\). In their sign convention the action
uses negative length. Our multiplier is \(-2i\,k_{m/q}(n)\) in the
notation of their \S4.3. The corresponding resonance condition also
appears in Gutkin's constant-angle criterion \cite[Theorem~1, Eq.~(6)]{gutkin}.
Here the squared transverse displacement gives a quantitative bound for
ordered stars on arbitrary convex bodies. The proof uses no smooth billiard
dynamics. The choice of the largest step below \(q/2\) enters both the
multiplier estimate and the description of the circle maximizers.

\medskip\hrule\medskip
\noindent\small\textbf{Contributions and status.}
a1gaoshanlaiyige participated in the research and verification of the
notes on odd stars at \href{https://doi.org/10.5281/zenodo.25698497}{Zenodo 10.5281/zenodo.25698497}. OpenAI Codex (GPT-6) performed mathematical analysis,
prepared the English manuscript and carried out the checks.
This work is primarily AI-generated. Only part has been checked and
understood by a human. It has not undergone external peer review.
No priority is claimed. The original manuscript text is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
\end{document}